\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\dis}{\operatorname{dis}}
\newcommand{\hgt}{\operatorname{ht}}
\newcommand{\nega}{\operatorname{neg}}
\newcommand{\odc}{\operatorname{o}}
\newcommand{\SB}{S^B_n}
\newcommand{\SC}{\widetilde{S}^C_n}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\s}{\mathsf{s}}
\newcommand{\lo}{\ell}
\newcommand{\e}{\mathsf{e}}
\newcommand{\tr}[2]{\langle(#1\ \,#2)\rangle}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\title{A formula for root heights in the\\ affine Weyl groups of types B, C, and D}
\hypersetup{pdftitle={A formula for root heights in the affine Weyl groups of types B, C, and D},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 26 December 2026}
\maketitle
\begin{abstract}
The height of a reflection in a crystallographic Coxeter group is the sum of the coefficients of its positive root in the simple roots, and the height of an arbitrary element is the smallest total height of a factorization into reflections. Lewis and Tenner asked for a combinatorial formula for the height of signed permutations with respect to the root system of type C, and of affine signed permutations with respect to the crystallographic root systems of affine type~C in which not both end roots are short. We give such formulas. For a signed permutation $w$ with $k$ negative entries, the height is half of the total displacement, minus $\lfloor k/2\rfloor$, plus the number of certain initial segments that $w$ preserves. In the affine case the height is a sum over the places between consecutive integers, up to symmetry. The formula also covers all crystallographic root systems of the affine types B and D. In all cases one factorization minimizes the contributions of all places at the same time. The combinatorial statements are formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $(W,S)$ be a crystallographic Coxeter group with a crystallographic root system, as in~\cite[Section~4.2]{lt2}. The positive roots correspond to the reflections of $W$. The \emph{height} $\hgt(t)$ of a reflection $t$ is the sum of the coefficients of its positive root as a linear combination of the simple roots, and the height of $w\in W$ is
\[
\hgt(w)=\min\{\hgt(t_1)+\dots+\hgt(t_k):\ w=t_1\cdots t_k\text{ with reflections }t_1,\dots,t_k\}.
\]
This generalizes the cost of an element, which Lewis and Tenner defined for the classical finite and affine Weyl groups in~\cite{lt}. In some cases the height has a simple description. For the symmetric group and for the group $\SB$ of signed permutations with the root system of type~B, the height of a reflection is half of its total displacement~\cite{lt2}, and then the height of every element is half of its total displacement \cite[Theorem~3.1]{lt}. Lewis and Tenner asked about other root systems \cite[Question~4.8]{lt2}.

\begin{quote}
Is there a nice combinatorial formula for the height of elements of $S^B_n$ with respect to the type C root system? What about for elements of $\widetilde{S}^C_n$ with respect to the other crystallographic root systems for this group?
\end{quote}

Here $\SC$ is the affine Weyl group of type~C. Its crystallographic root systems arise from an independent choice of the lengths of the two simple roots at the ends of the diagram: each of them is short or long. The ``other'' root systems are those in which at least one end root is long. If both are short, then the height is again half of the total displacement \cite{lt,lt2}. We answer both questions. We begin with the finite case, where the formula is particularly simple.

A \emph{signed permutation} is a bijection $w$ of $\{-n,\dots,n\}$ with $w(-i)=-w(i)$ for all~$i$. Let
\[
\dis(w)=\sum_{i=1}^n|w(i)-i|,\qquad \nega_j(w)=\#\{i:\ j<i\le n,\ w(i)<0\},
\]
and let $\odc(w)$ be the number of $j\in\{1,\dots,n-1\}$ such that $w$ maps $\{-j,\dots,j\}$ to itself and $\nega_j(w)$ is odd.

\begin{theorem}\label{thm:fin}
Let $n\ge2$. The height of $w\in\SB$ with respect to the root system of type~C is
\[
\hgt(w)=\frac{\dis(w)}2-\fl{\frac{\nega_0(w)}2}+\odc(w).
\]
\end{theorem}

For example, let $w(i)=-i$ for all $i$. Then $\dis(w)=n(n+1)$ and $\odc(w)=\#\{1\le j<n:\ n-j\text{ odd}\}=\fl{n/2}$. So $\hgt(w)=\binom{n+1}2$. For $n=2$ an optimal factorization consists of the reflections in the roots $\varepsilon_1+\varepsilon_2$ and $\varepsilon_2-\varepsilon_1$, which have heights $2$ and $1$.

For the affine groups let $n\ge2$, $M=n+1$, and $N=2M=2n+2$. The group $\SC$ consists of the bijections $w:\Z\to\Z$ with $w(-i)=-w(i)$ and $w(i+N)=w(i)+N$ for all $i$ \cite{ee}. These bijections fix all multiples of $M$. They are determined by the \emph{window} $[w(1),\dots,w(n)]$. We call the even multiples of $M$ the \emph{centers of the end $0$}, and the odd multiples of $M$ the \emph{centers of the end $n$}. We give each of the two ends one of the types $\s$ (short), $\lo$ (long), and $\e$ (even). For types $a$ of the end $0$ and $b$ of the end $n$ let
\[
G=G_{ab}=\{w\in\SC:\ \#\{i>0:w(i)<0\}\text{ is even if }a=\e,\ \#\{i>M:w(i)<M\}\text{ is even if }b=\e\}.
\]
So $G=\SC$ if no end is even, $G$ is the affine Weyl group of type~B if exactly one end is even, and of type~D if both ends are even.

Two integers are in the same \emph{class} if they are congruent modulo $N$ up to sign. Let $x\ne y$, and suppose that some element of $\SC$ exchanges $x$ and $y$. Then $\tr xy$ is the element that exchanges $x$ and $y$ and fixes all integers outside the classes of $x$ and $y$. If $x$ and $y$ are in the same class, then $x+y=2kM$ for some $k$, and we call $\tr xy$ a \emph{sign change} at the center $kM$. The reflections of $G$ are the elements $\tr xy$ where $x$ and $y$ are not multiples of $M$ and either are in different classes or belong to a sign change at a center whose end is not even (\cite[Section~2.1]{d}).

For $0\le j\le n$ the \emph{cut} $j$ is the place $j+\frac12$ on the real line, and its \emph{images} are the places $\pm(j+\frac12)+kN$ with $k\in\Z$. Every place $c\in\Z+\frac12$ is an image of exactly one of the cuts $0,\dots,n$. For $w\in\SC$ let $d_j(i)$ be the number of images of the cut $j$ between $i$ and $w(i)$, and let
\[
f_j=\sum_{i=1}^nd_j(i),\qquad m_j=\max_{1\le i\le n}d_j(i).
\]
The number $f_j$ is even \cite[Lemma~4]{d}. The cut $j$ has two \emph{sides}: the set $[-j,j]\cap\Z$, which contains a center of the end $0$, and the set $[j+1,N-j-1]\cap\Z$, which contains a center of the end $n$. We say that $w$ \emph{keeps} a side if $w$ maps this set to itself. Let $b_j=1$ if $f_j/2$ is odd and $w$ keeps a side that belongs to an end that is not short, and let $b_j=0$ otherwise. Let
\[
F_j(w)=\begin{cases}\max(f_j/2+b_j,\ m_j)&\text{if no end is short},\\ f_j/2+b_j&\text{if exactly one end is short}.\end{cases}
\]
Finally, let $c_j=1$ for $1\le j\le n-1$. For $j\in\{0,n\}$ let $c_j=1$, $\frac12$, or $0$ if the end $j$ has the type $\s$, $\lo$, or $\e$.

\begin{theorem}\label{thm:main}
Let $n\ge2$, and let at most one end be short. If both ends are even, let $n\ge3$. For all $w\in G$, the height with respect to the root system of $G$ in which the end roots have the given types is
\[
\hgt(w)=\sum_{j=0}^nc_jF_j(w).
\]
\end{theorem}

For the types $\lo\lo$ and $\s\lo$ (or $\lo\s$) this answers the second part of the question. If one end is even, we get the two crystallographic root systems of affine type~B, and if both ends are even, we get affine type~D. For example, let $n=2$ and let $w$ have the window $[-10,1]$. Then $(f_0,f_1,f_2)=(4,4,4)$, $(m_0,m_1,m_2)=(4,3,4)$, and all $b_j$ are~$0$. So the height of $w$ is $\frac42+3+\frac42=7$ for the types $\lo\lo$, and $\frac22+2+2=5$ for the types $\lo\s$. For the types $\s\s$ it is $\frac12\dis(w)=6$.

Both theorems follow from a stronger statement. For a reflection $t=\tr xy$ let $e_j(t)$ be the number of images of the cut $j$ between $x$ and $y$. Let $\kappa_j(t)=e_j(t)/2$ if $t$ is a sign change at a center of a short end, and $\kappa_j(t)=e_j(t)$ otherwise.

\begin{theorem}\label{thm:cuts}
Let $n\ge2$, let at most one end be short, and let $w\in G$.
\begin{enumerate}
\item[(a)] If $w=t_1\cdots t_k$ with reflections $t_i\in G$, then $\sum_i\kappa_j(t_i)\ge F_j(w)$ for all $j$.
\item[(b)] There is a factorization $w=t_1\cdots t_k$ into reflections of $G$ with $\sum_i\kappa_j(t_i)=F_j(w)$ for all~$j$ at the same time.
\end{enumerate}
\end{theorem}

In Section~\ref{sec:roots} we show that $\hgt(t)=\sum_jc_j\kappa_j(t)$, so Theorem~\ref{thm:cuts} implies Theorem~\ref{thm:main}. The case of types $\e\e$ of Theorem~\ref{thm:cuts} and most of its proof for ends that are not short are in~\cite{d}, where we answered the question from~\cite{lt} about the cost in affine type~D. (There all cuts have the weight $1$.) The new parts are the sign changes and the case of a short end.

\section{Roots}\label{sec:roots}
Let $V$ be the real vector space with the basis $\varepsilon_1,\dots,\varepsilon_n,\delta$, with the positive semidefinite form for which $\varepsilon_1,\dots,\varepsilon_n$ are orthonormal and $\delta$ is in the radical of the form. Let $v:\Z\to V$ be the map with
\[
v(i)=\varepsilon_i\ (1\le i\le n),\qquad v(-z)=-v(z),\qquad v(z+N)=v(z)+2\delta .
\]
Then $v(kM)=k\delta$. The group $\SC$ acts linearly on $V$ by $w\,v(z)=v(w(z))$ and $w\,\delta=\delta$. This action preserves the form, and $\tr xy$ acts as the reflection in the vector $v(y)-v(x)$. We take the simple roots $\alpha_j=v(j+1)-v(j)$ for $1\le j\le n-1$, and for the ends
\[
\alpha_0=\begin{cases}\frac12(v(1)-v(-1))=\varepsilon_1&(\s)\\ v(1)-v(-1)=2\varepsilon_1&(\lo)\\ v(2)-v(-1)=\varepsilon_1+\varepsilon_2&(\e),\end{cases}
\qquad
\alpha_n=\begin{cases}\frac12(v(n+2)-v(n))=\delta-\varepsilon_n&(\s)\\ v(n+2)-v(n)=2\delta-2\varepsilon_n&(\lo)\\ v(n+2)-v(n-1)=2\delta-\varepsilon_{n-1}-\varepsilon_n&(\e).\end{cases}
\]
These are the simple roots of the crystallographic root systems of $G$ (for the types $\e\e$ this needs $n\ge3$). The corresponding simple reflections are $\tr j{{j+1}}$ for $1\le j\le n-1$, $\tr{{-1}}1$ or $\tr{{-1}}2$ for the end $0$, and $\tr n{{n+2}}$ or $\tr{{n-1}}{{n+2}}$ for the end $n$.

\begin{lemma}\label{lem:ht}
For every reflection $t\in G$ we have $\hgt(t)=\sum_{j=0}^nc_j\kappa_j(t)$.
\end{lemma}
\begin{proof}
Let $t=\tr xy$ with $x<y$. Every root is $w\alpha$ with $w\in G$ and a simple root $\alpha$. The elements of $G$ fix all centers, so they map sign changes at a center to sign changes at the same center by conjugation. Hence the root of $t$ is $\pm\frac12(v(y)-v(x))$ if $t$ is a sign change at a center of a short end, and $\pm(v(y)-v(x))$ otherwise. We write $v(y)-v(x)$ as the sum of the differences $v(z+1)-v(z)$ with $x\le z<y$. By the symmetries of $v$, such a difference depends only on the cut $j$ with the image $z+\frac12$. It is $\alpha_j$ for $1\le j\le n-1$. For $j=0$ it is $v(1)-v(0)=\varepsilon_1$, which is $\alpha_0$, $\frac12\alpha_0$, or $\frac12(\alpha_0-\alpha_1)$ if the end $0$ has the type $\s$, $\lo$, or $\e$. In the same way, for $j=n$ it is $\delta-\varepsilon_n$, which is $\alpha_n$, $\frac12\alpha_n$, or $\frac12(\alpha_n-\alpha_{n-1})$. The sum of the coefficients in the simple roots is $c_j$ in all cases. So the sum of the coefficients of $\frac12(v(y)-v(x))$ or $v(y)-v(x)$, respectively, is $\sum_jc_j\kappa_j(t)\ge0$. Since the sum of the coefficients of a root is not $0$ if all coefficients have the same sign, this vector is the positive root of $t$.
\end{proof}

The proof also shows that $\kappa_j(t)$ is the coefficient of $\alpha_j$ for $1\le j\le n-1$ if no end is even, and for $j\in\{0,n\}$ if the end $j$ is short. If it is long, then $\kappa_j(t)$ is twice this coefficient. So if no end is even, the factorization in Theorem~\ref{thm:cuts}(b) minimizes the total coefficient of every simple root at the same time.

\section{Preliminaries}
We recall some facts from \cite[Section~2.2]{d}. Fix a cut $j$. We omit the index $j$ if there is no danger of confusion. The images of the cut divide the real line into \emph{regions}. We number them from left to right such that the region of $0$ has the number $0$, and we write $\rho(z)$ for the number of the region of $z$. Then
\begin{equation}\label{eq:rho}
\rho(-z)=-\rho(z),\qquad\rho(z+N)=\rho(z)+2,\qquad\rho(kM)=k,\qquad d(i)=|\rho(w(i))-\rho(i)| .
\end{equation}
The regions with even numbers are the translates of the side $[-j,j]$, and the regions with odd numbers are the translates of the other side. The parity of $\rho(z)$ depends only on the class of $z$, and we call it the \emph{type} of the class. If $w$ keeps a side, then the classes of its type do not cross the cut, and all other paths cross the regions of this type completely or not at all \cite[Lemma~5]{d}. Here the \emph{path} of $z$ is the interval between $z$ and $w(z)$. It goes up if $w(z)>z$ and down if $w(z)<z$. The paths of a class are the images of one path under the maps $z\mapsto\pm z+kN$. So $d(i)$ depends only on the class of $i$. Let $c$ be an image of the cut, and let $u(r)$ and $v(r)$ be the numbers of paths of a class $r$ that cross $c$ upwards and downwards. Then \cite[Lemma~4]{d}
\begin{equation}\label{eq:flux}
u(r)+v(r)=d(r),\qquad \sum_ru(r)=\sum_rv(r)=\frac f2 .
\end{equation}

Let $t=\tr xy$ be a reflection with $x<y$, and let $w'=wt$. We write $d'$, $f'$, $b'$ for the numbers of $w'$, and $e=\rho(y)-\rho(x)$. If $x$ and $y$ are in different classes, then
\begin{equation}\label{eq:diff}
d'(x)=|\rho(w(y))-\rho(x)|,\qquad d'(y)=|\rho(w(x))-\rho(y)|,\qquad d'(r)=d(r)\text{ for all other classes }r .
\end{equation}
So $|f-f'|\le2e$. If $t$ is a sign change at $kM$, then $\rho(x)+\rho(y)=2k$ and $\rho(w(x))+\rho(w(y))=2k$. So $d'(x)=|\rho(w(x))-\rho(y)|$, and $d'(r)=d(r)$ for all other classes. Hence
\begin{equation}\label{eq:same}
|f-f'|=|d(x)-d'(x)|\le e,\qquad e=2|\rho(x)-k| .
\end{equation}
In particular, $e$ is even. If $e=0$, then $d'=d$ and $F(w')=F(w)$.

\section{The lower bound}
\begin{lemma}\label{lem:low}
Let at most one end be short. For all $w\in\SC$, all reflections $t\in G$, and all $j$ we have $F_j(w)\le F_j(wt)+\kappa_j(t)$.
\end{lemma}
\begin{proof}
Suppose first that no end is short. If $x$ and $y$ are in different classes, this is \cite[Lemma~7]{d}. Let $t$ be a sign change. We may assume that $e\ge2$. By~\eqref{eq:same}, $f/2+b\le f'/2+e/2+1\le f'/2+e$ and $d(i)\le\max_rd'(r)+e$ for all $i$, so $F(w)\le F(w')+e$.

Now let exactly one end be short. Let $R$ be the type of the regions with centers of the other end. So $b=1$ if and only if $f/2$ is odd and $w$ keeps the regions of type $R$.

\emph{Sign changes at a center of the other end.} Here $\kappa=e$, and the claim follows from~\eqref{eq:same} as above.

\emph{Sign changes at a center $kM$ of the short end.} Here $\kappa=e/2$, and $f/2\le f'/2+\kappa$. So we may assume that $b=1$ and $f=f'+e$, and we have to show that $b'=1$. If $x$ has the type $R$, then $d(x)=0$. By~\eqref{eq:same}, $d'(x)+e=0$. So $e=0$, and nothing changes. If $x$ does not have the type $R$, then it has the type of $k$, and $e=2|\rho(x)-k|$ is divisible by $4$. So $f'/2=f/2-e/2$ is odd. The classes of type $R$ are the same for $w$ and $w'$, so $w'$ keeps the regions of type $R$, and $b'=1$.

\emph{Different classes.} Here $\kappa=e$, and $f/2\le f'/2+e$. Again we may assume that $b=1$ and $f=f'+2e$, that is,
\begin{equation}\label{eq:eq}
d(x)+d(y)=d'(x)+d'(y)+2e,
\end{equation}
and we have to show that $b'=1$. If neither $x$ nor $y$ has the type $R$, then $w'$ keeps the regions of type $R$. Moreover, $e$ is even, because $x$ and $y$ have the same type. So $f'/2=f/2-e$ is odd. If both have the type $R$, then $d(x)=d(y)=0$, and by~\eqref{eq:eq} $e=0$ and $d'(x)=d'(y)=0$. So $w'$ keeps the regions of type $R$, and $f'=f$. If exactly one of them has the type $R$, then $e$ is odd. By symmetry, let $x$ have the type $R$. Then $d(x)=0$, and $d(y)\le e+d'(x)$ by the triangle inequality. By~\eqref{eq:eq}, $d'(y)+e\le0$, a contradiction.
\end{proof}

Since $F_j(1)=0$, Theorem~\ref{thm:cuts}(a) follows by induction on the number of factors.

For Theorem~\ref{thm:cuts}(b) it is enough to show the following. The factorization then follows by induction on $\sum_jF_j(w)$, because $\sum_j\kappa_j(t)>0$ for every reflection $t$, and (a) shows that equality holds.

\begin{proposition}\label{prop:step}
Let at most one end be short, and let $w\in G$ with $w\ne1$. There is a reflection $t\in G$ with $F_j(wt)+\kappa_j(t)\le F_j(w)$ for all $j$.
\end{proposition}

If $e_j(t)=0$, then the inequality follows from Lemma~\ref{lem:low} for $wt$ and $t$. So we only need to consider cuts with $e_j(t)>0$.

\section{The upper bound if no end is short}
We use the proof of \cite[Proposition~8]{d}. It treats the types $\e\e$ and finds a reflection $\tr xy$ with $x$ and $y$ in different classes. Such reflections are in all groups $G$. The evenness conditions are used only at one point, in \cite[Section~6.1]{d}. There $w(y)<y$, the integer $y-1=kM$ is a center, and the class of $y$ satisfies $f_j<2d_j(y)$ for the cut $j$ with the images $y-\frac12$ and $y-\frac32$. So $j\in\{0,n\}$ is the end of $kM$. The argument there needs that $f_j$ is divisible by $4$ for $w$ and for all $w'\in G$, and that all $d_j(i)$ are even. The second property holds for all $w\in\SC$, and the first one holds if the end $j$ is even. So it remains to consider the case that the end $j$ is long.

In this case we take the sign change $t=\tr{{y-2}}y$ at $kM$. We have $e_j=2$ and $e_i=0$ for $i\ne j$. We omit $j$. Let $q=d(y)-2$. Since $w(kM)=kM$, we have $w(y)\le y-2$. So $\rho(w(y))\le\rho(y-2)=\rho(y)-2$, and $d'(y)=d'(y-2)=\rho(y-2)-\rho(w(y))=q$. Hence $f'=f-2$. Since $f$ is even, $f\le2d(y)-2$ and $f'/2\le q$. For all other classes $r$ we have $d'(r)=d(r)\le f-d(y)\le q$. The number $q$ is even. So if $f'/2$ is odd, then $f'/2+1\le q$. Together, $F(w')\le q=d(y)-2\le F(w)-2$, and $\kappa(t)=2$.

\section{The upper bound if one end is short}
Let exactly one end be short, and let $R$ be as in the proof of Lemma~\ref{lem:low}. Let $w\in G$ with $w\ne1$. We call $x<y$ an \emph{allowed} pair if $x$ and $y$ are not multiples of $M$ and either are in different classes or satisfy $x+y=2kM$ for a center $kM$ of the short end. We call it an allowed \emph{descent pair} if in addition
\[
A\le x<y\le D\qquad\text{with }A=w(y),\ D=w(x).
\]
Let $L=\max_i|w(i)-i|>0$. Since $w(-i)=-w(i)$, there is a $t$ with $t-w(t)=L$.

\subsection{There is an allowed pair over the longest path}
Suppose that there is a $u<t\le w(u)$ such that $(u,t)$ is allowed. Then $w(t)\le u$, because otherwise $w(u)-u>t-w(t)=L$. So $(u,t)$ is an allowed descent pair, and $w(u)-w(t)\ge t-w(t)=L$. For all descent pairs we have $D-A\le(D-x)+(y-A)\le2L$. We choose an allowed descent pair $(x,y)$ for which $D-A$ is as large as possible. So $D-A\ge L$. Let $s$ be an integer that is not in the classes of $x$ and $y$. Then
\begin{equation}\label{eq:g}
\text{if }s<y,\text{ then }w(s)\le D;\qquad\text{if }s>x,\text{ then }w(s)\ge A .
\end{equation}
For the first claim, suppose that $s<y$ and $w(s)>D$. If $s\ge A$, then $(s,y)$ is an allowed descent pair with $w(s)-w(y)>D-A$, a contradiction. If $s<A$, then $w(s)-s>D-A\ge L$, a contradiction. The second claim is symmetric.

We show that $t'=\tr xy$ satisfies Proposition~\ref{prop:step}. Fix a cut with $e>0$, and let $a=\rho(x)-\rho(A)$ and $g=\rho(D)-\rho(y)$. If $x$ and $y$ are in different classes, then $d(x)=e+g$, $d(y)=a+e$, $d'(x)=a$, $d'(y)=g$, and $f'=f-2e$. If they are in the same class, then $a=g$, $d(x)=a+e$, $d'(x)=a$, and $f'=f-e$. So $f'/2+\kappa(t')=f/2$ in both cases, and we have to show that $b'\le b$. Let $b'=1$. So $f'/2$ is odd, and $w'$ keeps the regions of type $R$.

\emph{Claim: neither $x$ nor $y$ has the type $R$.} Suppose that $x$ has the type $R$, and let $\ell=\rho(x)$. Since $w'(x)=A$, we have $\rho(A)=\ell$ and $a=0$. Suppose that a class $r$ that does not contain $x$ or $y$ crosses the cut. Its paths cross the regions of type $R$ completely, and some path of $r$ goes down over the region $\ell$. It starts above $x$ and ends below $A$, a contradiction to~\eqref{eq:g}. So only the classes of $x$ and $y$ contribute to $f'$. If they are the same class, then $f'=d'(x)=0$, a contradiction. So they are different, and $f'=d'(x)+d'(y)=g$. Since $f'>0$, $y$ does not have the type $R$. Since $f'/2$ is odd, $g\ge2$, and therefore $\rho(D)=\rho(y)+g\ge\ell+3$.

The center $(\ell+1)M$ belongs to the short end, because its region does not have the type $R$. Let $z^*=2(\ell+1)M-z$ for $z\in\Z$. Then $\rho(x^*)=\rho(A^*)=\ell+2$. So $x<x^*<D$ and $A^*<D$. Moreover $w(x^*)=D^*<x^{**}=x$. So $(x,x^*)$ is an allowed descent pair, and
\[
w(x)-w(x^*)=D-D^*>D-A,
\]
because $A^*<D$ implies $A>D^*$. This contradicts the choice of $(x,y)$. The case that $y$ has the type $R$ follows by the symmetry $z\mapsto-z$, which maps the descent pair $(x,y)$ to the descent pair $(-y,-x)$. This proves the claim.

By the claim, $w$ agrees with $w'$ on the classes of type $R$, so $w$ keeps the regions of type $R$. If $x$ and $y$ are in different classes, then $\kappa=e$ is even, because $x$ and $y$ have the same type. If $t'$ is a sign change at $kM$, then $x$ has the type of $k$, and $\kappa=e/2=|\rho(x)-k|$ is even. So $f/2=f'/2+\kappa$ is odd, and $b=1$.

\subsection{There is no allowed pair over the longest path}
Now suppose that $(u,t)$ is not allowed for all $u$ with $u<t\le w(u)$. We consider the cut $j$ with the image $c=t-\frac12$. By assumption, no class except the class of $t$ crosses $c$ upwards. Since the path of $t$ crosses $c$ downwards, \eqref{eq:flux} shows that the class of $t$ has at least one path that crosses $c$ upwards. Let it be the path of $u$. The paths of the integers $t+kN$ go down, so $u+t=2kM$ for some $k$. Since $(u,t)$ is not allowed, $kM$ does not belong to the short end. The other paths of this class that go up are the paths of $u+iN$ with $i\ne0$, and $(u+iN)+t=2(k+i)M$. If $i$ is odd, then $(k+i)M$ belongs to the short end. So these paths do not cross $c$. The set of all $i$ such that the path of $u+iN$ crosses $c$ consists of consecutive integers, and it contains $0$ but no odd integer. So it is $\{0\}$. By~\eqref{eq:flux}, $f_j=2$ and $d_j(t)=2$, and no other class crosses the cut~$j$.

We omit $j$. Since $\rho(t-1)=\rho(t)-1$ and $u\le t-1$, we have $2k-\rho(t)=\rho(u)\le\rho(t)-1$, so $\rho(t)\ge k+1$. Since $w(t)=2kM-w(u)\le2kM-t=u$, we have $\rho(t)-2=\rho(w(t))\le\rho(u)=2k-\rho(t)$, so $\rho(t)\le k+1$. Hence $\rho(t)=k+1$ and $\rho(w(t))=k-1$. The region $k$ has the type $R$, and the class of $t$ does not. So $w$ keeps the regions of type $R$, $f/2=1$ is odd, and $F(w)=2$.

Suppose that $t-1$ is not a multiple of $M$. It is not in the class of $t$, because $N$ is even. We take the reflection $\tr{{t-1}}t$. It has $\kappa_j=1$ and $\kappa_i=0$ for $i\ne j$. We have $\rho(t-1)=\rho(w(t-1))=k$. So $d'(t-1)=d'(t)=1$ and $f'=2$. Since the class of $t-1$ has the type $R$, $w'$ does not keep the regions of type $R$. So $F(w')=1$.

Suppose that $t-1$ is a multiple of $M$. Since it is in the region $k$, it is $kM$, and $j$ is the end of $kM$. If this end is even, then $f_j$ is divisible by $4$, a contradiction to $f_j=2$. So it is long. We take the sign change $\tr{{t-2}}t$ at $kM$. It has $\kappa_j=2$ and $\kappa_i=0$ for $i\ne j$. Now $\rho(w'(t))=\rho(w(t-2))=2k-\rho(w(t))=k+1=\rho(t)$. So $f'=0$ and $F(w')=0$.

This completes the proof of Proposition~\ref{prop:step} and of Theorems~\ref{thm:main} and~\ref{thm:cuts}.

\section{Signed permutations}
\begin{proof}[Proof of Theorem~\ref{thm:fin}]
We consider the types $\lo\lo$. We extend $w\in\SB$ to $\Z$ by $w(M)=M$ and $w(i+N)=w(i)+N$. So we identify $\SB$ with the group of all $w\in\SC$ that map $[-n,n]$ to itself. This is the parabolic subgroup for the simple roots $\alpha_0=2\varepsilon_1,\alpha_1,\dots,\alpha_{n-1}$, which are the simple roots of the root system of type~C. Its reflections are the reflections of $\SC$ that map $[-n,n]$ to itself, and they have the same positive roots.

No path of $w$ crosses the cut $n$, so $F_n(w)=0$. Hence all reflections $t_i$ in the factorization of Theorem~\ref{thm:cuts}(b) satisfy $\kappa_n(t_i)=0$ and map $[-n,n]$ to itself. So the height of $w$ in $\SB$ is the same as in $\SC$, and
\[
\hgt(w)=\tfrac12F_0(w)+\sum_{j=1}^{n-1}F_j(w).
\]

Let $0\le j<n$. The integers in $[-n,n]$ are in the regions $-1,0,1$ of the cut $j$. We show that
\begin{equation}\label{eq:fin}
F_j(w)=\frac{f_j}2+b_j,\qquad b_j=1\text{ if and only if $w$ keeps $[-j,j]$ and $\nega_j(w)$ is odd}.
\end{equation}
Suppose that $w$ keeps $[-j,j]$. Then only the $i\in[1,n]$ with $i>j$ and $w(i)<0$ cross the cut, and $d_j(i)=2$ for them. So $f_j/2=\nega_j(w)$. If $w$ keeps the other side, then all paths that cross the cut cross complete regions with odd numbers. Since the regions $\pm1$ are the first and the last region that contain integers of $[-n,n]$, no path of $i\in[1,n]$ crosses the cut, and $f_j/2=0$ is not odd. This proves the claim about $b_j$. It remains to show that $m_j\le f_j/2+b_j$. We have $m_j\le2$. So this is clear if $f_j\ge4$, if $m_j\le1$ (because $f_j$ is even), and if $f_j=0$. Let $f_j=m_j=2$. Then only one class crosses the cut, and its paths go from the region $1$ to the region $-1$ or back. So $w$ keeps $[-j,j]$ and $f_j/2=1$ is odd. Hence $b_j=1$, which proves~\eqref{eq:fin}.

For $j=0$ the condition that $w$ keeps $\{0\}$ holds. So $f_0/2=\nega_0(w)$, and $\frac12F_0(w)=\lceil\nega_0(w)/2\rceil$. Moreover $\sum_{j=0}^{n-1}f_j=\dis(w)$. Therefore
\[
\hgt(w)=\left\lceil\frac{\nega_0(w)}2\right\rceil+\frac{\dis(w)}2-\nega_0(w)+\odc(w),
\]
which is the formula in Theorem~\ref{thm:fin}.
\end{proof}

\section{Formalization and checks}
\begin{sloppypar}
Theorem~\ref{thm:cuts} and the formula of Theorem~\ref{thm:fin} are formalized in Lean~4 \cite{lean} with Mathlib \cite{mathlib}. The files are in the repository
\end{sloppypar}
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}
\end{center}
\begin{sloppypar}\noindent
(commit \texttt{4eab827faa2be2cf15f6191ff06c03d6d0e6fd89}). The main statements are as follows, with some symbols written in ASCII. As in~\cite{d}, \texttt{InC n w} means $w\in\SC$, \texttt{Cl n x y} means that $x$ and $y$ are in the same class, \texttt{cr n j x y} is the number of images of the cut $j$ between $x$ and $y$, and \texttt{crs n w j} is $f_j$.
\end{sloppypar}
{\small
\begin{verbatim}
inductive End | short | long | even

def InG (a b : End) (n : Nat) (w : Equiv.Perm Int) : Prop :=
  InC n w /\
    (a = .even -> Even {i : Int | 0 < i /\ w i < 0}.ncard) /\
    (b = .even ->
      Even {i : Int | i < n + 1 /\ (n + 1 : Int) < w i}.ncard)

def IsRf (a b : End) (n : Nat) (t : Equiv.Perm Int) : Prop :=
  InG a b n t /\ exists x y : Int, x != y /\ t x = y /\ t y = x /\
    forall i, Not (Cl n i x) -> Not (Cl n i y) -> t i = i

def ed (a b : End) (k : Int) : End := if (2 : Int) | k then a else b

def Lng (a b : End) (n : Nat) (t : Equiv.Perm Int) : Prop :=
  exists x k : Int,
    t x != x /\ x + t x = (2 * n + 2) * k /\ ed a b k != .short

def coef (a b : End) (n : Nat) (t : Equiv.Perm Int) (j : Nat) : Nat :=
  if Lng a b n t then crs n t j else crs n t j / 2

def KeepsE (a b : End) (n : Nat) (w : Equiv.Perm Int)
    (j : Nat) : Prop :=
  (a != .short /\ forall i : Int, |i| <= j -> |w i| <= j) \/
  (b != .short /\ forall i : Int, |i - (n + 1)| <= n - j ->
    |w i - (n + 1)| <= n - j)

def htf (a b : End) (n : Nat) (w : Equiv.Perm Int) (j : Nat) : Nat :=
  max (crs n w j / 2 +
      if KeepsE a b n w j /\ Odd (crs n w j / 2) then 1 else 0)
    (if a != .short /\ b != .short
      then (Icc (1 : Int) n).sup fun i => cr n j i (w i) else 0)

theorem Bargain.height_formula (hn : 2 <= n)
    (hab : a != .short \/ b != .short) (hw : InG a b n w) :
    (exists l : List (Equiv.Perm Int),
      (forall t in l, IsRf a b n t) /\ l.prod = w /\
      forall j <= n,
        (l.map fun t => coef a b n t j).sum = htf a b n w j) /\
    forall l : List (Equiv.Perm Int),
      (forall t in l, IsRf a b n t) -> l.prod = w ->
      forall j <= n,
        htf a b n w j <= (l.map fun t => coef a b n t j).sum

theorem Bargain.finite_C (hn : 2 <= n) (h : Fin' n w) :
    IsLeast {c : Rat | exists l : List (Equiv.Perm Int),
      (forall t in l, IsRfB n t) /\ l.prod = w /\
      (l.map (htC n)).sum = c}
      ((dis n w : Rat) / 2 - (neg n w 0 / 2 : Nat) + oddc n w)
\end{verbatim}
}
\begin{sloppypar}
The second condition in \texttt{InG} counts the $i<M$ with $w(i)>M$. By $w(N-i)=N-w(i)$ this is the same number as in the introduction. For a reflection $t$ of $G$, \texttt{Lng a b n t} means that $t$ is a sign change at a center of a long end, because $G$ contains no sign changes at the centers of an even end. The number \texttt{coef a b n t j} is $\kappa_j(t)$. It is defined by the numbers $f_j$ of the reflection: for $t=\tr xy$ these are $2e_j(t)$ if $x$ and $y$ are in different classes, and $e_j(t)$ if $t$ is a sign change (\texttt{cz\_diff} and \texttt{cz\_mir}). In the second theorem, \texttt{Fin' n w} means that $w\in\SC$ maps $[-n,n]$ to itself, \texttt{IsRfB n t} means that $t$ is a reflection with this property, \texttt{neg n w j} is $\nega_j(w)$, \texttt{oddc n w} is $\odc(w)$, and \texttt{htC n t} is $\frac12\kappa_0(t)+\sum_{j=1}^{n-1}\kappa_j(t)$ for the types $\lo\lo$. The theorem \texttt{weighted\_height} is the consequence of Theorem~\ref{thm:cuts} for arbitrary nonnegative weights of the cuts. With the weights $c_j$ this is Theorem~\ref{thm:main}. Lemma~\ref{lem:ht}, which connects these numbers with the roots, is not formalized.
\end{sloppypar}

\begin{sloppypar}
The formal proof follows this note. The three cases of Lemma~\ref{lem:low} for one short end are \texttt{ps\_long}, \texttt{ps\_flip}, and \texttt{ps\_low}, and the case without a short end is \texttt{low\_flip} and \texttt{low\_cut}. Proposition~\ref{prop:step} is \texttt{stepL} for no short end and \texttt{stepS} for one short end. The claim in the proof is \texttt{no\_new}.
\end{sloppypar}

{\raggedright The files are \path{Proofs/RhLow.lean}, \path{Proofs/RhShort.lean}, \path{Proofs/RhLong.lean}, \path{Proofs/RhMain.lean}, and \path{Proofs/RhFin.lean}. They use the files of~\cite{d}. The file \path{Proofs/Check/HeightF.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.\par}

We found the formulas by computer. We compared Theorem~\ref{thm:main} with the exact heights of about $40\,000$ elements for $n=2,3,4,5$ and different types of the ends, which we computed with Dijkstra's algorithm, and Theorem~\ref{thm:fin} with the exact heights of all signed permutations for $n\le5$. We also compared Lemma~\ref{lem:ht} with the coefficients of roots that we generated from the simple roots, for $n=3,4,5$. There were no exceptions. We searched for earlier answers to the question on 26 December 2026 (arXiv, OpenAlex, Zenodo, and GitHub) and found none.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic; Version~1 was reviewed with Gemini, Google) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}